\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,txfonts,indentfirst}
\usepackage[a4paper,textwidth=15cm,textheight=24.25cm,centering,headheight=14pt]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,linktoc=all,hyperfootnotes=false]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\eps}{\varepsilon}
\allowdisplaybreaks
\newcommand{\dd}{\,\mathrm d}
\newcommand{\one}{\mathbf 1}
\newcommand{\cK}{\mathcal K}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\SL}{\mathrm{SL}_2(\R)}
\newcommand{\pa}{p_{\mathrm{sig}}}
\hypersetup{pdfauthor={Ziming Wang},
pdftitle={Critical weak bounds for lattice heights and Strichartz estimates for real quadratic forms}}
\title{\bfseries Critical weak bounds for lattice heights and\\
Strichartz estimates for real quadratic forms}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}

\begin{document}
\maketitle
\vspace{-1cm}
\begingroup
\renewcommand\thefootnote{}
\endgroup
\begin{abstract}
For the direct sum of $d$ copies of the standard representation of $\mathrm{SL}_2(\R)$, we prove
a sharp weak $L^{2/d}$ bound for the lattice height along expanding horocycle segments.
The initial lattice ranges over a compact set. The critical moment grows logarithmically
for the standard lattice. We deduce a lossless unit-time Strichartz estimate on the torus
at $p=2+8/d$ for every nonsingular real quadratic form, including the fourth moment in
signature $(2,2)$. A separate estimate for large values gives the scaling bound for
$p>2+4/a$, where $a$ is the larger inertia index. Both bounds are uniform on compact
families of nonsingular forms.
\end{abstract}
\begingroup
\small
\linespread{0.90}\selectfont
\tableofcontents
\endgroup

\section{Introduction}
\subsection{Background and motivation}
Let $G$ be a nonsingular real symmetric matrix of order $d\ge1$. For a frequency cutoff
$N\ge2$ and complex coefficients $f$ supported in $[-N,N]^d\cap\Z^d$, write
$$
Q(n)=n^{\mathsf T}Gn,\quad
E_G f(x,t)=\sum_{|n|_\infty\le N} f(n)e(n\cdot x+tQ(n)),\quad
e(z)=\exp(2\pi iz).
$$
We ask when the $\ell^2$ to $L^p(\T^d\times[0,1])$ norm of $E_G$ has the order
$N^{s(p)}$ given by the full frequency box, where $s(p)=d/2-(d+2)/p$.
If $G$ has $n_+$ positive and $n_-$ negative eigenvalues, set
$$
a=\max(n_+,n_-),\quad \pa=2+\frac4a,\quad p_*=2+\frac8d.
$$
A rational subspace of dimension $d-a$ on which $Q$ vanishes gives the competing
power $(d-a)(1/2-1/p)$. It agrees with $s(p)$ at $\pa$.

For diagonal forms Bourgain and Demeter \cite{BD} bounded the norm by the larger of
these two powers of $N$, up to $N^\eps$. In the discussion following their
hyperbolic Strichartz corollary they asked about removing this loss above $\pa$
and about improving the bound on irrational tori. Killip and Vi\c{s}an
\cite[Theorem~1.1]{KV} obtained the scaling estimate above $\pa$ for positive
diagonal forms. Ba\c{s}ako\u{g}lu and Wang \cite[Theorem~1.4]{BW} proved the
corresponding result for rectangular hyperbolic tori. For diagonal forms with
$n_+=n_-$, Liu and Zheng \cite[Theorem~1.1]{LZ} removed the loss throughout the range,
including $\pa=p_*$. They also proved the full range for the standard hyperbolic
operator on $\T^3$ \cite[Theorem~1.1]{LZ3}.

There are two useful reductions for fixed forms. If an invertible rational change of
variables diagonalizes $G$, we can clear denominators to get an integral matrix $U$
with $U^{\mathsf T}GU$ diagonal. Split the frequencies into cosets $n=b+Um$
of $U\Z^d$. On each coset the linear term in $m$ translates $U^{\mathsf T}x$
at each time. The map $x\mapsto U^{\mathsf T}x$ is surjective and preserves Haar probability,
and the new box has size
$O_U(N)$. The diagonal estimates therefore apply, with constants depending on $U$.
For a fixed nonsingular indefinite integral matrix, Henriot and Hughes \cite{HH} proved a
truncated restriction estimate for $p>2+4/d$ above the level $C N^{d/4}\|f\|_2$.
At $p=p_*$ the complementary integral for $\|f\|_2=1$ is at most
$C^{p_*-2}N^{d(p_*-2)/4}\|E_G f\|_2^2= C^{p_*-2}N^2$.
This too gives the scaling estimate at $p_*$ for those forms.

For real forms with mixed terms there need not be a rational change of coordinates.
In dimension four Yang \cite[Corollary~6.3(i)]{Y} obtained the unit-time estimate
above $\pa$ for forms of finite projective type, as a consequence of a longer time
estimate. In this condition the vector $u$ of upper triangular entries, normalized by
a nonzero entry, satisfies $|u-m/b|_\infty\ge c b^{-\mu}$ for some $c,\mu>0$ and
all $m\in\Z^{10}$, $b\in\N$. This prevents simultaneous approximation of all the
coefficients from producing large values away from zero on the time scales used there.

For instance, consider
$$
Q(n)=n_1^2-n_2^2+n_3^2-n_4^2+2\alpha n_1n_2
$$
with $\alpha$ a Liouville number. Its signature is $(2,2)$, and the normalized
vector fails this Diophantine condition. Write $G=A+\alpha B$ with
$A,B$ rational. A rational congruence diagonalizing $G$ would diagonalize both
$A$ and $B$ by irrationality. Then $A^{-1}B$ would have real spectrum, whereas
its first block has eigenvalues $\pm i$. Our fourth-moment estimate applies to
this example with a constant uniform for bounded $\alpha$.

Two earlier results of the author concern different ranges. For indefinite binary
forms \cite[Theorem~1.1]{prev} determines the norm at each cutoff for $p>4$.
In particular it includes the scaling bound for $p\ge6$ and gives the upper bound
$N^{1/2-1/p}$ for $4<p<6$. Interpolation at $2$ and $6$ gives the latter bound
throughout $[2,6]$. For positive definite $G$ in dimension $d\ge2$,
\cite[Theorem~1.1]{flat} gives a bound independent of $N$ for $2<p<2+2/d$ under
a uniform lower ellipticity assumption. Here we study the scaling range for
all signatures and the endpoint for balanced signature.

\subsection{Main results}
\begin{theorem}\label{main}
Let $\mathcal G$ be a compact set of nonsingular real symmetric matrices of order $d$.
For $G\in\mathcal G$, $N\ge2$ and every interval $I$ of length one we have
\begin{equation}\label{scaling}
\|E_G f\|_{L^p(I\times\T^d)}\lesssim_{\mathcal G,p} N^{s(p)}\|f\|_2
\end{equation}
if $\pa<p\le\infty$ or $p=p_*$. The power of $N$ is optimal.
For $2\le p\le p_*$ we also have
\begin{equation}\label{small}
\|E_G f\|_{L^p(I\times\T^d)}
\lesssim_{\mathcal G,p} N^{(d/2)(1/2-1/p)}\|f\|_2 .
\end{equation}
The exponent in \eqref{small} is sharp for every fixed form vanishing on a rational
subspace of dimension $d/2$.
\end{theorem}

For equal indices the two ranges meet at $\pa=p_*$. In particular, for every form of
signature $(2,2)$,
$$
\|E_G f\|_{L^4(I\times\T^4)}\lesssim N^{1/2}\|f\|_2 .
$$
When the indices differ, \eqref{scaling} improves \eqref{small} on $(\pa,p_*)$.
We do not treat the endpoint $\pa$ for general indefinite forms with unequal indices.
In the definite case even the standard torus has a logarithm in the critical moment
\cite[Theorem~1.2]{Wei}. Below $\pa$ our estimates leave open the optimal arithmetic
gain for general irrational forms. Translating time changes only the phases of the
coefficients. For $|I|\ge1$, a covering by at most $2|I|$ unit intervals gives the
same estimates with an additional factor $O(|I|^{1/p})$.

The estimate at $p_*$ follows from a distribution bound for lattices.
Let $\SL$ act on $\R^d\oplus\R^d$ by the same matrix on each coordinate pair. Write
$$
g_L(x,y)=(x/L,Ly),\quad u_t(x,y)=(x,y-tx).
$$
For a full lattice $\Lambda$ define
$$
\alpha_k(\Lambda)=\max_{\dim W=k}\vol(W/(W\cap\Lambda))^{-1},\quad
P(\Lambda)=\max_{0\le k\le2d}\alpha_k(\Lambda).
$$
The maximum runs over subspaces spanned by lattice vectors. Volumes refer to
the induced Euclidean metric and $\alpha_0=1$.

\begin{theorem}\label{tail}
For every compact set $\cK$ of full lattices in $\R^{2d}$, uniformly in
$\Lambda\in\cK$, $L\ge1$ and $H\ge1$,
\begin{equation}\label{critical}
|\{t\in[-1,1]:P(g_Lu_t\Lambda)\ge H\}|\lesssim_{\cK} H^{-2/d}.
\end{equation}
For $\Lambda=\Z^{2d}$ and $1\le H\le(L/4)^d$ the reverse inequality holds
even with $\alpha_d$ on $[0,1]$.
\end{theorem}

Eskin, Margulis and Mozes \cite{EMM} used heights of sublattices in quantitative
lattice counting. For the representation above, Buterus, G\"otze, Hille and Margulis
\cite[Theorem~5.12]{BGHM} proved that for $h\in\SL$ and $\beta d>2$,
$$
\int_{\mathrm{SO}(2)} P(hk\Lambda)^\beta\,\mathrm d\sigma(k)
\lesssim_\beta P(\Lambda)^\beta\|h\|^{d\beta-2},
$$
where $\sigma$ is Haar probability. At $h=g_L$, Chebyshev's inequality on compact
families gives $H^{-2/d}(L^d/H)^{\beta-2/d}$ up to a constant depending on $\beta$.
The second factor can grow when $H\ll L^d$.

The strong moment above already implies \eqref{scaling} for $p_*<p<\infty$.
Indeed, set $\theta=1-2/p$ and $\beta=(p-2)/4>2/d$.
The triangular factorization used for \eqref{rotation} transfers that moment
to $g_Nu_t$ on $[-1,1]$. By the kernel bound in Section~\ref{app},
$$
\left\|\|K_N(t,\cdot)\|_\infty^\theta\right\|_{L^{p/2}([-1,1])}
\lesssim N^{d\theta/2+2(d\beta-2)/p}=N^{2s(p)}.
$$
Spatial interpolation and Young's inequality in time now give the result
by duality. At $p=p_*$ this argument would need the critical strong moment.
Our argument for the weak bound uses their comparison of
two subspaces of the same rank with their intersection and sum
\cite[Lemma~5.11, (5.65)]{BGHM}. Strictly concave weights on the ranks give an extra
power of decay whenever two subspaces compete. We locate the last scale at which
this happens and estimate a single subspace on each of the remaining intervals.

\subsection{Organization}
Sections~\ref{prelim} and \ref{induction} prove Theorem~\ref{tail} and its rotation
analogue. Section~\ref{app} deduces a weak estimate for quadratic Weyl sums and
proves \eqref{scaling} at $p_*$ by time convolution. In Section~\ref{arcs} we extend
the high-value estimate of \cite[Proposition~2.1]{prev} to arbitrary dimension.
The proof uses all the invariant factors of the Hessian of a single integral form.
Section~\ref{removal} combines this estimate with decoupling to prove
\eqref{scaling} above $\pa$.

\subsection{Notation}
We use the following conventions.
\begin{itemize}
\item The torus $\T^d=\R^d/\Z^d$ carries Haar probability. We use Lebesgue measure in
time and counting measure on frequencies. The exponent $p'$ is conjugate to $p$.
\item We write $A\lesssim B$ if $A\le CB$ and $A\sim B$ if both comparisons hold.
Constants may depend on $d$, fixed exponents, smooth cutoffs and the indicated
compact sets. They are independent of the scale, the data and the time translate.
\item We use $|\cdot|$ for the Euclidean norm or Lebesgue measure, $|\cdot|_\infty$
for the maximum norm and $\|\cdot\|$ for the Euclidean operator norm of a matrix.
Dyadic numbers are integer powers of two.
\end{itemize}

\section{Two estimates for subspaces}\label{prelim}
Write $m=2d$ and $\rho_k=\bigwedge^k$ for the exterior power
of the action. For a rational subspace $W$ relative to
$\Lambda$ let $v_W$ be the wedge of a basis of $W\cap\Lambda$.
It is determined up to sign. Set
$$
D_W(L,t)=|\rho_k(g_Lu_t)v_W|,\quad
\alpha_k(L,t)=\alpha_k(g_Lu_t\Lambda),\quad
P(L,t)=P(g_Lu_t\Lambda).
$$
Thus $\alpha_k(L,t)$ is the reciprocal of the minimum of
$D_W(L,t)$ over subspaces of rank $k$.
A bounded set contains only finitely many points of the exterior lattice, so these
minima are attained. The space of lattices carries the quotient topology of
$\mathrm{GL}_m(\R)/\mathrm{GL}_m(\Z)$. A compact set has representatives in a compact
subset of $\mathrm{GL}_m(\R)$, by a finite covering with local sections. Thus on compact
families the nonzero exterior lattice vectors are uniformly bounded away from zero.

\subsection{A sublevel estimate}
For $1\le k<m$ define $r_k=\min(k,m-k)$. Denote by $E$ the
orthogonal projection onto the invariant vectors of $\rho_k$.
The orthogonal complement is invariant as well, since the
transpose of each acting matrix is the action of its transpose.
In particular $E$ commutes with the action.

\begin{lemma}\label{poly}
Suppose $|(1-E)v|\ge c|v|>0$. Then for $K\ge1$ and $0<M\le C_0$,
\begin{equation}\label{polysub}
|\{z\in[0,1]:|\rho_k(g_Ku_z)v|\le M|v|\}|
\lesssim_{c,C_0,d} K^{-1} M^{1/r_k}.
\end{equation}
\end{lemma}
\begin{proof}
The representation is a direct sum of real symmetric powers
$\operatorname{Sym}^r(\R^2)$ with $0\le r\le r_k$. Indeed
the defining space is a sum of $d$ copies of $\R^2$. Expanding
its exterior power gives tensor products of trivial factors
and at most $r_k$ standard factors. Repeatedly decompose
$\operatorname{Sym}^j\otimes\R^2$ into $\operatorname{Sym}^{j+1}$
and, for $j\ge1$, $\operatorname{Sym}^{j-1}$. Multiplication has an equivariant
right inverse given by symmetrization. Its kernel is the image of the injection
$P\mapsto (Pe_1)\otimes e_2-(Pe_2)\otimes e_1$ from degree $j-1$,
as follows by dimension. This map is equivariant since the alternating tensor is fixed.
Choose a summand of degree $r>0$ where the component has
norm at least a fixed multiple of $|v|$. In that summand
the coefficient of the last basis vector $e_2^r$ after the
action is $K^r$ times a polynomial in $z$ of degree at most $r$.
Indeed $u_z e_1=e_1-ze_2$ and $u_z e_2=e_2$. The coefficient
vector of this polynomial has norm comparable to the norm of
the chosen component. Its supremum on $[0,1]$ is therefore
$\gtrsim_c |v|$ by equivalence of norms.

If the set in \eqref{polysub} has measure $\ell>0$, choose
$r+1$ points of it separated by at least $\ell/(3r+3)$.
Lagrange interpolation bounds the polynomial on $[0,1]$ by
$C\ell^{-r}K^{-r}M|v|$. Hence
$\ell\lesssim K^{-1}M^{1/r}$, which implies \eqref{polysub}.
\end{proof}

\subsection{Two subspaces of the same rank}
For $0\le k\le m$ define
$$
w_k=d/2-(k-d)^2/(4d),\quad \beta_k=1/w_k.
$$
These positive weights satisfy $w_k\ge r_k/2$ for interior
ranks and $\beta_k\ge2/d$. For $1\le j\le r_k$,
\begin{equation}\label{gap}
w_{k-j}+w_{k+j}=2w_k-j^2/(2d).
\end{equation}
Take $\delta=1/(2d^3)$. Since $w_k\le d/2$, \eqref{gap} gives
$$
(\beta_k+\delta)(w_{k-j}+w_{k+j})
\le 2-\frac{j^2}{2dw_k}+d\delta \le 2-\frac1{2d^2}.
$$

At a fixed lattice let $D_W$ denote the covolume on $W$.
For two distinct rational subspaces $W,U$ of dimension $k$
write $k-j=\dim(W\cap U)$. We have
\begin{equation}\label{submod}
D_{W\cap U}D_{W+U}\le D_WD_U .
\end{equation}
The intersection lattice is primitive in each of the two section lattices.
Extend a basis of it to a basis of each. The joint parallelepiped has volume at most
$D_W D_U/D_{W\cap U}$ by orthogonal projection. Its generators
may span a sublattice of finite index in the lattice of the sum,
which only decreases the covolume on the left.
Consequently, if $D_W,D_U\le C/A$ for $A\ge1$, there is
$i\in\{k-j,k+j\}$ such that
\begin{equation}\label{gain}
\alpha_i\gtrsim_C A^{(\beta_k+\delta)w_i}.
\end{equation}
Indeed the reciprocal covolumes for the intersection and the
sum have product at least $A^2/C^2$, so \eqref{gap} gives
the result.

\section{The critical distribution estimate}\label{induction}
We prove simultaneously for every rank and every dyadic $N\ge1$
that
\begin{equation}\label{ind}
|\{t\in[-1,1]:\alpha_k(N,t)\ge H\}|
\le C_* H^{-\beta_k}\quad(H\ge1).
\end{equation}
All auxiliary constants below are independent of $C_*$.
Compactness takes care of $N=1$ and the ranks zero and $m$.
Assume \eqref{ind} at all smaller dyadic scales. It suffices
to treat $H$ above a large fixed threshold. In particular,
by \eqref{gain} the set where two different rank $k$ subspaces
at a fixed smaller scale have covolume at most $C/A$ has measure
\begin{equation}\label{competition}
\lesssim_C C_* A^{-\beta_k-\delta}
\quad(A\ge1).
\end{equation}
This follows by summing over $i$ and using $\beta_i w_i=1$.
We use the trivial measure bound if the threshold in
\eqref{gain} is less than one.

\subsection{Two earlier scales}
Fix a pair $(t,W)$ with $D_W(N,t)\le1/H$. Let $R$ be the
largest dyadic scale between $1$ and $N$ such that
$D_W(R,t)\ge2/H$. This exists by compactness. The largest
and smallest singular values of $\rho_k(g_2)$ give
\begin{equation}\label{R}
R<N,\quad 2/H\le D_W(R,t)\le 2^{r_k+1}/H .
\end{equation}
For fixed $t$ the square of $D_W(L,t)$ is a sum of powers of
$L$ with nonnegative coefficients in the coordinate wedge basis.
Thus $\log D_W(L,t)$ is convex in $\log L$. The secant slope between
$R$ and $N$ is negative, so every secant slope to its left is negative as well.
Consequently $D_W(S,t)\ge D_W(R,t)$ whenever $1\le S\le R$.
The invariant component has norm at most $1/H$ at all these
scales, since it has the same norm at scale $N$.
Hence at every such $S$ the noninvariant component has length
at least $\sqrt3/2$ times the full length.

For a constant $B$ to be chosen, say that $W$ has a competitor
at scale $S$ if another rank $k$ subspace $U$ satisfies
$D_U(S,t)\le B D_W(S,t)$. Choose the largest dyadic $S\le R$
with a competitor, or $S=1$ if there is none. These definitions
involve only finitely many scales and countably many rational
subspaces. We estimate the measure of the union over the choices
of $W$, distinguishing $S<R$ from $S=R$.

For each fixed $S$ partition $[-1,1]$ into intervals $I$
of length $S^{-2}$ with left endpoints $t_0$. At either
$L=S$ or $L=2S$, the covolume of every subspace changes by
at most a fixed factor $C_d$ on $I$, since
$$
g_Lu_t=u_{L^2(t-t_0)}g_Lu_{t_0}.
$$
Here $C_d$ bounds the norms of both the shears and their inverses in all exterior
powers for parameters of modulus at most four. Choose $B>C_d^2$. If the pair $(t,W)$ occurs on $I$, then
$v=\rho_k(g_Su_{t_0})v_W$ satisfies $|(1-E)v|\gtrsim |v|$ by
the same bounded shear. Write $K=N/S$ and let $A$ be dyadic
with $A\le1/D_W(S,t)<2A$. We have $A\le H/2$ and
$$
g_Nu_t=g_Ku_{S^2(t-t_0)}g_Su_{t_0}.
$$
At $t_0$ we have $|v|\sim A^{-1}$ by the shear bound. Taking
$M=1/(H|v|)\lesssim A/H$ and $z=S^2(t-t_0)$, Lemma~\ref{poly} bounds
the proportion of $I$ occupied by the selected times for this fixed $W,S,A$ by
\begin{equation}\label{fraction}
C K^{-1}(A/H)^{1/r_k}
\one_{\{K\ge (H/(2A))^{1/r_k}\}} .
\end{equation}
For the cutoff here compare the two covolumes at the same $t$.
Indeed $1/H\ge D_W(N,t)\ge K^{-r_k}D_W(S,t)>K^{-r_k}/(2A)$.

\subsection{Intervals with a unique choice}
If $S<R$, there is no competitor at $2S$. Our choice of $B$
implies that $W$ uniquely minimizes the covolume at $(2S,t_0)$,
so only one $W$ can occur in $I$ in this case.
Indeed, $D_U(2S,t_0)>BC_d^{-2}D_W(2S,t_0)$ for every other $U$.
For the successive minima $\lambda_i$ of $g_{2S}u_t\Lambda$ with respect to the
Euclidean ball, the minimizing property at $t$ and Minkowski's second theorem give
$$
D_W(2S,t)\le \prod_{i=1}^k\lambda_i
\le \left(\prod_{i=1}^m\lambda_i\right)^{k/m}
\lesssim \vol(\R^m/\Lambda)^{k/m}\lesssim1.
$$
Since $D_W(S,t)\le2^{r_k}D_W(2S,t)$, we have $A\gtrsim1$.

For fixed $S,A$ take the union of all the selected intervals.
Its length is at most two. If $A$ is large enough, $S=1$ is
impossible by compactness. Hence at $S$ we have a competitor.
The two covolumes are $O(1/A)$ throughout the interval. By
\eqref{competition} the total length in this case is at most
$C C_* A^{-\beta_k-\delta}$.
Multiply these bounds by \eqref{fraction} and sum over the
dyadic $K=N/S$. There is no sum over $R$ here. Its only roles
were to assure a large noninvariant component and uniqueness
at $2S$. The geometric sum is bounded by
$$
\sum_{\substack{K\ {\rm dyadic}\\K\ge (H/(2A))^{1/r_k}}}
K^{-1}(A/H)^{1/r_k}\lesssim (A/H)^{2/r_k}\le (A/H)^{\beta_k}.
$$
Here $2/r_k\ge\beta_k$ and $A/H\le1$. For $A\le A_0$ use the length bound two.
Using the other bound for larger $A$ leaves the convergent sum
$\sum_{A>A_0}A^{-\delta}\lesssim A_0^{-\delta}$ over dyadic $A$. Thus the
total measure is at most
\begin{equation}\label{one}
\left(C(A_0)+C C_* A_0^{-\delta}\right)H^{-\beta_k}.
\end{equation}

\subsection{Intervals with several choices}
Suppose $S=R$. By \eqref{R}, $A\sim H$, and $S>1$ for the
large thresholds under consideration. Hence a competitor exists.
Group the intervals by the dyadic size $J\le P(S,t_0)<2J$.
For fixed $S,J$ their total length is at most
\begin{equation}\label{length}
C C_*\min(H^{-\beta_k-\delta},J^{-2/d}).
\end{equation}
The first bound follows from \eqref{competition} and bounded
variation. The second follows by summing \eqref{ind} at scale
$S<N$ over the ranks, using $\beta_i\ge2/d$.

Every candidate $W$ has covolume at most a fixed constant
at $(S,t_0)$. The shortest nonzero vector there has length
at least $(2J)^{-1}$. Minkowski's second theorem in the
transformed subspace supplies $k$ linearly independent vectors
of length at most $C J^{k-1}$. By packing, there are at most
$C J^{mk}$ choices for each vector. Thus the number of
subspaces to consider in one interval is at most $C J^b$
with $b=m^3$. By \eqref{fraction} the occupied proportion
is at most $C\min(1,J^b/K)$.

Choose $0<\eta,\theta<1$ so small that
$(1-\eta)(\beta_k+\delta)\ge\beta_k+\delta/2$ for every $k$
and $b\theta<\eta/d$. Taking the geometric mean of the two
bounds in \eqref{length} with weights $1-\eta,\eta$ and
using $\min(1,J^b/K)\le J^{b\theta}K^{-\theta}$, we bound the
measure for this group by
$$
C C_* H^{-\beta_k-\delta/2}J^{-\eta/d}K^{-\theta}.
$$
The dyadic sums in $J,K$ converge. Choose $A_0$ first, making
the coefficient of $C_*$ in \eqref{one} at most $1/4$ after
factoring out $H^{-\beta_k}$. Next choose the lower threshold
on $H$ so that the last sum costs at most $C_*H^{-\beta_k}/4$.
Finally take $C_*$ large enough for the bounded thresholds,
the initial conditions and $2C(A_0)$. This proves \eqref{ind}.
Comparison with the nearest dyadic scale and summation over
the ranks prove \eqref{critical}.

\subsection{Rotation averages}
For Haar probability $\sigma$ on $\mathrm{SO}(2)$, we obtain
\begin{equation}\label{rotation}
\sigma\{k:P(hk\Lambda)\ge H\}\lesssim_{\cK} H^{-2/d}
\quad(h\in\SL,\ \Lambda\in\cK,\ H\ge1).
\end{equation}
By the singular value decomposition it suffices to take $h=g_L$
with $L\ge1$, since left rotations preserve all the covolumes.
On $|\theta|\le\pi/4$ write
$$
k_\theta=
\begin{pmatrix}
\sec\theta&-\sin\theta\\0&\cos\theta
\end{pmatrix}u_{-\tan\theta}.
$$
Conjugating the triangular matrix by $g_L$ multiplies its
off-diagonal entry by $L^{-2}$. The matrix and inverse remain
uniformly bounded. Thus \eqref{critical}, with $t=-\tan\theta$,
gives \eqref{rotation} on this arc. For the other three arcs
absorb a fixed rotation into the initial compact family.

\subsection{Sharpness}
For $\Lambda=\Z^{2d}$ take the intervals
$$
\left[\frac aq-\frac{1}{8N^2},\frac aq\right],\quad
1\le a\le q\le N/2,\quad (a,q)=1 .
$$
They are disjoint by separation of reduced fractions. On such
an interval the vectors $g_Nu_t(qe_i,ae_i)$, $1\le i\le d$,
are mutually orthogonal with lengths at most $2q/N$.
Thus $\alpha_d(N,t)\ge(N/(2q))^d$. For $L\ge2$ the number
of these fractions with denominators at most $L$ before
the restriction $q\le N/2$ is $\gtrsim L^2$. Indeed fewer
than $\sum_{n\ge2}n^{-2}<0.65$ times $\lfloor L\rfloor^2$
of the ordered pairs in the integer square have a common
factor, and at least half the remaining pairs have $a\le q$.
Taking $L=N/(2H^{1/d})$ gives the lower bound of
Theorem~\ref{tail} with scale $N$, which need not be dyadic here. Since
$P(N,t)\lesssim_{\cK}N^d$ by the smallest singular values
on the exterior powers, we conclude that
$$
\int_0^1 P(g_Nu_t\Z^{2d})^{2/d}\dd t\sim\log(2+N).
$$

\section{Kernel estimates and the endpoint}\label{app}
\subsection{The kernel distribution}
Fix a smooth compactly supported $\phi$ equal to one on
$[-1,1]^d$. Let
$$
K_N(t,x)=\sum_{n\in\Z^d}|\phi(n/N)|^2 e(n\cdot x+tQ(n)).
$$
\begin{proposition}\label{kernel}
For $\lambda\ge1$ one has
\begin{equation}\label{weyl}
|\{t\in[-1,1]:\|K_N(t,\cdot)\|_\infty>\lambda N^{d/2}\}|
\lesssim\lambda^{-4/d}.
\end{equation}
For any fixed nonsingular rational $G$ the reverse inequality holds
on $[0,1]$ for $1\le\lambda\le c_G N^{d/2}$ with a sufficiently
small $c_G>0$ depending also on the cutoff.
\end{proposition}

\begin{proof}
Following the lattice approach to quadratic sums in
\cite[Sections~3--5]{BGHM}, expand the modulus squared and
group terms by their difference $h$. Poisson summation in the
other variable gives, for $B>2d$,
$$
|K_N(t,x)|^2\lesssim_B N^d
\sum_{|h|\le CN}\sum_{b\in\Z^d}(1+N|b-2tGh|)^{-B}.
$$
Indeed the amplitudes $|\phi(y+h/N)\phi(y)|^2$ have common
compact support and uniformly bounded derivatives of every
fixed order. The lattice
$\Lambda_G=\{(2Gh,b): h,b\in\Z^d\}$ ranges over a compact
family. For any full lattice $\Gamma$ in $\R^{2d}$ the number
of its points in the ball of radius $R\ge1$ is
$O_d(R^{2d}P(\Gamma))$. If the points span an $i$-dimensional
space, choose $i$ independent vectors among them. The lattice
they generate has covering radius at most $iR$ in this space,
so the same holds for the full section lattice. Comparing the
volumes of its disjoint Voronoi cells with a ball of radius
$(i+1)R$ gives the result, including the trivial case $i=0$.

Apply this bound with $\Gamma=g_Nu_t\Lambda_G$ at dyadic
sizes of $1+N|b-2tGh|$, using $|2Gh|/N\lesssim1$. Summation
yields
$$
\|K_N(t,\cdot)\|_\infty\lesssim
N^{d/2}P(g_Nu_t\Lambda_G)^{1/2}.
$$
Theorem~\ref{tail} proves \eqref{weyl}.

For the reverse bound fix a positive integer $b$ such that
$bG$ has integer entries. Take $t=a/q+\delta$ with $a/q$ as in
the sharpness argument and $-c/N^2\le\delta\le0$ for a sufficiently
small $c>0$. The phase $e(aQ(n)/q)$ is periodic modulo $bq$.
For each residue $r\bmod bq$ let
$$
s_r=\sum_{n\equiv r\bmod bq}|\phi(n/N)|^2 e(\delta Q(n)).
$$
The real parts give $\sum_r |s_r|\gtrsim N^d$. Averaging
$|K_N(t,x)|^2$ over $x=l/(bq)$ with $l\bmod bq$ gives
$\sum_r|s_r|^2\gtrsim_G N^{2d}q^{-d}$ by finite Fourier
orthogonality and Cauchy--Schwarz. Sum the disjoint intervals
for $q\le c' N\lambda^{-2/d}$, choosing $c'$ small and then
$c_G$ small enough that the cutoff is at least two.
\end{proof}

In particular the strong time moment of order $4/d$ of the
spatial supremum is comparable to $N^2\log(2N)$ for each such
rational form. Indeed, for $X(t)=N^{-d/2}\|K_N(t,\cdot)\|_\infty$ the layer-cake formula gives
$$
\int_0^1 X(t)^{4/d}\dd t
=\frac4d\int_0^{C N^{d/2}}\lambda^{4/d-1}|\{t\in[0,1]:X(t)>\lambda\}|\dd\lambda .
$$
Use the trivial bound below one and \eqref{weyl} above it. The matching lower
bound follows by integrating up to $c_G N^{d/2}$ for large $N$, and by spatial
Parseval for bounded $N$.

\subsection{Time convolution}
Suppose $2<p,q<\infty$ and $8/p=d(1-2/q)$. We have
\begin{equation}\label{mixed}
\|E_G f\|_{L_t^p([0,1];L_x^q)}
\lesssim N^{2/p}\|f\|_2 .
\end{equation}
Indeed, use the extension operator with coefficient multiplier
$\phi(n/N)$. Its composition with its adjoint is convolution
by $K_N$ on the time interval. At each time difference,
the spatial $L^2$ operator norm is bounded by $\|\phi\|_\infty^2$.
Interpolation gives the $L^{q'}\to L^q$ norm bound
$C\|K_N(t,\cdot)\|_\infty^\theta$ for $\theta=1-2/q$.
By \eqref{weyl} this last function on $[-1,1]$ has weak
$L^{p/2}$ norm $O(N^{d\theta/2})$ since $4/(d\theta)=p/2$.
Extend the input and time kernel by zero from $[0,1]$ and $[-1,1]$, respectively.
Minkowski's inequality in space reduces the estimate for the composition to
convolution in time. For the scalar kernel $w$ and $r=p/2>1$ we have
$$
\int_E |w(t)|\dd t\lesssim_r \|w\|_{L^{r,\infty}}|E|^{1-1/r}
$$
by integration of its distribution function. Thus convolution by $|w|$ maps
$L^1$ to $L^{r,\infty}$, by integrating against translates of $\one_E$, and
$L^{r',1}$ to $L^\infty$, by duality. Here $L^{r,s}$ denotes a Lorentz space.
Real interpolation at $1/2$ with fine index $p'$ gives the weak Young inequality
$$
\|w*F\|_p\lesssim_p \|w\|_{L^{r,\infty}}\|F\|_{p'},
$$
since $1/p'=(1+1/r')/2$, $1/p=1/(2r)$ and $L^{p,p'}\subset L^p$.
The composition maps $L_t^{p'}L_x^{q'}$ into $L_t^pL_x^q$ with norm
$O(N^{d\theta/2})$. Pairing with the input bounds the squared $\ell^2$ norm of
the adjoint. Duality and $d\theta/4=2/p$ prove \eqref{mixed}.

Taking $p=q=p_*$ gives \eqref{scaling} at $p_*$.
Interpolation with space-time $L^2$ gives \eqref{small}.
The full box with normalized constant coefficients gives a
lower bound of order $N^{s(p)}$ from $|x|\le c/N$ and
$0\le t\le c/N^2$. If $Q$ vanishes on a rational subspace of
dimension $d/2$, choose independent integer columns spanning it
and write $B$ for their matrix. Test on $Bk$ for
$|k|_\infty\le c_B N$. The map $x\mapsto B^{\mathsf T}x$ sends
Haar probability to Haar probability by surjectivity. Normalized
constant data give the order in \eqref{small} by taking
$B^{\mathsf T}x$ within $c/N$ of the origin on the smaller torus.

For a compact family of symmetric matrices of fixed rank $r\ge1$ in $d$ variables,
\eqref{mixed} gives, for $2<p,q<\infty$,
$$
\|E_G f\|_{L_t^pL_x^q}
\lesssim N^{(d-r)(1/2-1/q)+2/p}\|f\|_2,\quad
8/p=r(1-2/q).
$$
In fact some principal minor of order $r$ is bounded away from
zero since the sum of those minors is the product of the nonzero
eigenvalues. At fixed remaining frequencies the affine terms in
that block give a modulation and a spatial translation depending
on time. Writing $F_m$ for the resulting slice at the remaining frequency $m$, Bernstein's
inequality and Parseval in the remaining spatial variables, followed by the triangle
inequality in $L_t^{p/2}L_x^{q/2}$ in the other variables, give
$$
\|E_G f\|_{L_t^pL_x^q}
\lesssim N^{(d-r)(1/2-1/q)}
\left(\sum_m\|F_m\|_{L_t^pL_x^q}^2\right)^{1/2}.
$$
The principal blocks can be chosen from a compact family of invertible matrices
since the product of the nonzero eigenvalues is bounded away from zero in modulus.
Apply \eqref{mixed} to each $F_m$ and sum the squared coefficient norms.

\section{Large values for general forms}\label{arcs}
Here $G$ is again nonsingular. Our goal is a high-value estimate for every $p>2+4/d$. The level we use is
higher than the one in the integral case of Henriot and Hughes \cite{HH}.
For a fixed real matrix, the integral approximation can change with $N$.
Following the binary argument of \cite[Section~2]{prev}, we choose one primitive
integral form for all times at which the kernel is large at a given $N$.
The dependence on this form will cancel in the sum over denominators.

\subsection{A convolution estimate on major arcs}
We adapt the time convolution and divisor estimates of
\cite[Lemmas~2.5--2.8]{KV}. The dilation in \eqref{dilt}
will depend on the elementary divisors of an integral matrix.
For $R\ge1$ and $h>0$ let
$$
\Phi_{R,h}(t)=
\sum_{R\le q<2R}\sum_{\substack{a\in\Z\\(a,q)=1}}
\psi((t-a/q)/h),
$$
where $\psi$ is a fixed nonnegative smooth compactly supported
function at least one on $[-2,2]$.
For $2<p<\infty$ and $\eps>0$ choose an integer $b\ge 2$ so large
that $p_0=2b/(b-1)<\min(p,2+\eps/2)$. When $(2R)^b\le h^{-1}$,
\begin{equation}\label{time}
\|\Phi_{R,h}*\|_{L^{p'}(\T)\to L^p(\T)}
\lesssim_{p,\eps} R^{(2+\eps)/p} h^{2/p}.
\end{equation}
Indeed, the $L^1$ to $L^\infty$ bound is constant by separation
of reduced fractions. The multiplier at $l\in\Z$ is
$h\widehat\psi(hl)\sum_{R\le q<2R} c_q(l)$ with the Ramanujan
sum $c_q(l)=\sum_{a\bmod q}^*e(al/q)$. Its modulus is at most
$$
2R h|\widehat\psi(hl)|D_{2R}(l),\quad
D_X(l)=\#\{d\in\N:d\le X,\ d\mid l\},
$$
where the star restricts $a$ to units. Indeed M\"obius inversion gives
$c_q(l)=\sum_{s\mid(q,l)}s\mu(q/s)$. Each $s\le2R$ divides at most $2R/s$
denominators. This also applies to $l=0$, with $D_X(0)=\lfloor X\rfloor$. For $Y\ge h^{-1}$,
$$
\sum_{|l|\le Y}D_{2R}(l)^b\lesssim_{b,\eta} Y R^\eta
\quad(\eta>0).
$$
In the expansion, the least common multiple $d$ of the divisors
is at most $(2R)^b\le Y$. For a given $d$ there are at most
$\tau(d)^b$ choices and $O(Y/d)$ multiples including zero.
Since $\tau(d)$ denotes the number of positive divisors, the elementary divisor
bound gives $\sum_{d\le(2R)^b}\tau(d)^b/d\lesssim_{b,\eta}R^\eta$.

Rapid decay and summation on dyadic ranges now bound the
$\ell^b$ norm of the multiplier by $O_{b,\eta}(R^{1+\eta}
h^{1-1/b})$. By Hausdorff--Young and H\"older this is a bound
from $L^{p_0'}$ to $L^{p_0}$. Interpolation with the $L^1$ to $L^\infty$ bound uses weight $p_0/p$ on
the former estimate. Since $(1-1/b)p_0=2$, taking
$(1+\eta)p_0\le 2+\eps$ proves \eqref{time}. For $c>0$, the norm on $[0,1]$ for
convolution with $\Phi_{R,h/c}(t/c)$ is bounded by
\begin{equation}\label{dilt}
C_{p,\eps} R^{(2+\eps)/p} h^{2/p}\max(1,1/c)^{2/p},
\quad (2R)^b h/c\le1.
\end{equation}
Indeed rescale the two variables in the bilinear pairing by $c$,
giving $c^{2/p}$ after the two $p'$ norms are accounted for.
Split $[0,1/c]$ into $\lceil1/c\rceil$ intervals of length at
most one, periodize on each, and apply \eqref{time}. Summing by
H\"older costs $\lceil1/c\rceil^{2/p}$.

\subsection{The possible major arcs}
Write $A$ for the vector of the $l=d(d+1)/2$ coefficients
of $Q$ in the monomial basis, with Hessian $H_A=2G$.
Fix a small $\kappa>0$ and consider only times
\begin{equation}\label{large}
|t|\le1,\quad \|K_N(t,\cdot)\|_\infty\ge N^{d-\kappa}.
\end{equation}
We use the slicing argument in the proof of
\cite[Proposition~2.3]{Y}. For each $w$ in
$\{e_i:1\le i\le d\}\cup\{e_i+e_j:1\le i<j\le d\}$, there is a sum along a lattice line parallel to $w$
of size $\gtrsim N^{1-\kappa}$. Indeed at most $O(N^{d-1})$
lines meet the support. For a reduced Dirichlet approximation
$u/v$ to $\xi=tQ(w)$ with $v\le N$,
$|\xi-u/v|\le1/(vN)$, the one-dimensional estimate underlying
\cite[Lemma~2.2]{KV} bounds this line sum by
$$
C N \left(v(1+N^2|\xi-u/v|)\right)^{-1/2}.
$$
To see uniformity for the cutoffs here, take an integer point
on the line in the support as origin. The rescaled amplitudes
have common bounded support and uniformly bounded derivatives.
Poisson summation modulo $v$ gives normalized Gauss sums bounded
by $(2/v)^{1/2}$ by differencing. Each real integral is bounded
by $C N(1+N^2|\xi-u/v|)^{-1/2}$ by the second derivative test.
Only a bounded number of the shifts spaced by $1/v$ are within
$C/v$ of the stationary range. At distance comparable to $j/v$
outside that range repeated integration by parts bounds the
integral by $C_m N(jN/v)^{-m}$. The sum for $m=2$ is sufficient
since $N^2|\xi-u/v|\le N/v$.

It follows that $v\lesssim N^{2\kappa}$ and each error is
$O(N^{-2+2\kappa})$. Subtraction recovers the mixed coefficients via
$Q(e_i+e_j)-Q(e_i)-Q(e_j)=2G_{ij}$.
Take the least common multiple of the $l$ denominators, of size $O(N^{2l\kappa})$.
If the resulting integer vector vanishes, use $|A|\gtrsim1$. Otherwise divide the
vector by the greatest common divisor of its entries and reduce the scalar fraction.
This gives either $|t|\lesssim N^{-2+2\kappa}$
or
\begin{equation}\label{approx}
|tA-aB/q|\lesssim N^{-2+2\kappa},\quad
1\le q\lesssim N^{2l\kappa},\quad a\ne0,\quad(a,q)=1,
\end{equation}
with a primitive integral coefficient vector $B$. Here the
integer $a$ is local to this argument. For $D=|B|_\infty$
we have $D\lesssim q/|a|$ and
$\operatorname{dist}(B,\R A)\lesssim N^{-2+(2l+2)\kappa}$.
For $(4l+2)\kappa<1$, any two possible vectors $B$ have
integral exterior product of norm
$O(N^{-2+(4l+2)\kappa})<1$ for large $N$.
Thus they agree up to sign. Choose the sign so that
$B=cA+O(N^{-2+(2l+2)\kappa})$ for some $c\sim D$, $c>0$.

Let $H_B$ be the integral Hessian of $B$ and $d_1\mid\cdots\mid d_d$
its positive Smith invariants. For large $N$,
$$
d_1\le2,\quad \prod_j d_j=|\det H_B|\sim D^d .
$$
The gcd of the entries of $H_B$ divides two, since only the coefficients of the
squares are doubled. Also $H_B/c=H_A+o(1)$ uniformly, so the determinant bound
follows by compactness. Denote the eigenvalues of $H_A^{-1}H_B$, counted with multiplicity, by $\zeta_j$,
and set $c_j=\operatorname{Re}\zeta_j$. They are comparable to $D$ since the
matrix differs from $cI$ by $O(N^{-2+(2l+2)\kappa})$.
For a choice in \eqref{approx} define
$$
\theta=\min_j|t-c_j a/q|,\quad
g_j=(q,d_j),\quad W=q\left(\prod_j g_j\right)^{-1/d}.
$$
We have
\begin{equation}\label{smith}
\theta\lesssim N^{-2+2\kappa},\quad
\|K_N(t,\cdot)\|_\infty\lesssim
N^d\left(W(1+N^2\theta)\right)^{-d/2}.
\end{equation}
Indeed the singular values $s_j$ of
$E=tH_A-(a/q)H_B$ are $O(N^{-2+2\kappa})$. The eigenvalues
of $H_A^{-1}E$ have the same upper bound in modulus,
giving the bound for $\theta$, and the characteristic polynomial gives
$$
\prod_j s_j=|\det E|=|\det H_A|\prod_j|t-\zeta_j a/q|
\gtrsim\theta^d.
$$
This holds even for nonreal eigenvalues or repeated roots.

Writing $Q_B$ for the polynomial with coefficients $B$, Poisson summation on
the residue classes modulo $q$ gives
$$
\begin{aligned}
K_N(t,x)&=\sum_{\nu\in\Z^d} S_q(\nu)\mathcal I_E(x-\nu/q),\\
S_q(\nu)&=q^{-d}\sum_{y\bmod q}e((aQ_B(y)+\nu\cdot y)/q),\\
\mathcal I_E(z)&=\int_{\R^d}|\phi(y/N)|^2 e(z\cdot y+y^{\mathsf T}Ey/2)\dd y.
\end{aligned}
$$
On taking the squared modulus of $S_q(\nu)$, the sum in $y$ for a difference $h$ vanishes unless
$aH_B h=0\bmod q$. Since $(a,q)=1$, Smith normal form gives
$$
|S_q(\nu)|^2\le q^{-d}|\ker(H_B\bmod q)|=q^{-d}\prod_j g_j=W^{-d}.
$$
No invertibility modulo $q$ is needed. Diagonalizing $E$ bounds the oscillatory integral for
the closest spatial shift by
$$
C N^d\prod_j(1+N^2s_j)^{-1/2}
\lesssim N^d(1+N^2\theta)^{-d/2}.
$$
The second inequality uses
$\prod_j(1+N^2s_j)\ge1+N^{2d}|\det E|\gtrsim(1+N^2\theta)^d$.
For the first inequality one may expand the rotated amplitude
in a Fourier series on a fixed larger cube with a product
cutoff. The coefficients are uniformly absolutely summable
and the one-dimensional second derivative test is uniform
in the linear terms. For a nearest $\nu_0$ to $qx$ and $\nu\ne\nu_0$, the rescaled linear
frequency has size $N|x-\nu/q|\gtrsim (N/q)|\nu-\nu_0|$. The quadratic part
has first and second derivatives $O(N^{2\kappa})$ on the rescaled support.
Since $1-2l\kappa>2\kappa$, integration by parts in the direction of the linear
frequency gives
$$
\sum_{\nu\ne\nu_0}|\mathcal I_E(x-\nu/q)|
\lesssim_m N^d (N/q)^{-m}
\quad(m>d).
$$
Choose $m(1-2l\kappa)>d\kappa$ to absorb this bound in the nearest-shift estimate.
For the approximation by zero, the same integral calculation
uses $\theta=|t|$, $W=1$, $q=1$.

\subsection{Summing the elementary divisors}
\begin{lemma}\label{high}
For $2+4/d<p<\infty$ there is a $\delta_0>0$ such that
for $\|f\|_2=1$,
\begin{equation}\label{highbound}
\int_{\{|E_G f|>N^{d/2-\delta_0}\}} |E_G f|^p
\lesssim N^{ps(p)}
\end{equation}
on the unit time interval.
\end{lemma}
\begin{proof}
Choose $\eps>0$ with $\sigma=d(1-2/p)/2-(2+\eps)/p>0$.
Choose $b$ as in \eqref{time} and then $\kappa$ so small that
$(2lb+2l+4)\kappa<1$. Partition the times in \eqref{large}
by choosing a measurable approximation (breaking ties in a fixed order)
and grouping only by the minimizing index $j$, the tuple $(g_i)_i$, and dyadic sizes
$R\le q/g_d<2R$, $H\le1+N^2\theta<2H$.
Within a group we take the union over all the selected fractions $a/q$.
The indicator of this union is bounded by
$\Phi_{R,h/c'}(t/c')$ for $h=H/N^2$ and $c'=c_j/g_d$,
since $c_ja/q=c'a/(q/g_d)$ with $a$ and $q/g_d$ coprime.
Here $H\lesssim N^{2\kappa}$, $R\le q$ and $1/c'\lesssim q$, so
$(2R)^b h/c'\lesssim N^{-2+(2lb+2l+2)\kappa}\le1$ for large $N$. On this set $W$
varies by at most a factor two and
\begin{equation}\label{saving}
R\max(1,1/c')\lesssim W,\quad
W\gtrsim q^{1/d}\gtrsim D^{1/d}.
\end{equation}
In fact $(\prod_i g_i)^{1/d}\le g_d$ by divisibility and
$(\prod_i g_i)^{1/d}\lesssim D$ by the determinant bound.
Writing $U=(\prod_i g_i)^{1/d}$, we obtain
$$
R\le q/g_d\le q/U,\quad R/c'\le q/c_j\lesssim q/D\lesssim q/U,
\quad W^d\ge q/2
$$
since $g_1\le2$ and $g_i\le q$. This proves \eqref{saving}.

For fixed time difference the spatial $L^2$ operator norm is bounded by
$\|\phi\|_\infty^2$ even after the time restriction. Interpolating this with
\eqref{smith}, then applying \eqref{dilt} in time, bounds the
$L^{p'}\to L^p$ norm for this part of the kernel by
$$
C N^{d(1-2/p)}(WH)^{-d(1-2/p)/2}
R^{(2+\eps)/p} h^{2/p}\max(1,1/c')^{2/p}
\lesssim N^{2s(p)}(WH)^{-\sigma}.
$$
Indeed $d(1-2/p)-4/p=2s(p)$ and
$R^{(2+\eps)/p}\max(1,1/c')^{2/p}\lesssim W^{(2+\eps)/p}$.
For the summation, \eqref{saving} gives $W\ge R$ and $W\gtrsim D^{1/d}$.
Applying each bound to half the power yields
$(WH)^{-\sigma}\lesssim D^{-\sigma/(2d)}R^{-\sigma/2}H^{-\sigma}$. The number of tuples is at most
$$
\prod_i\tau(d_i)\lesssim_\sigma
\left(\prod_i d_i\right)^{\sigma/(2d^2)}\lesssim_\sigma D^{\sigma/(2d)}.
$$
The $D$ factors cancel, and the sums over dyadic $R,H\ge1$ converge uniformly. The zero approximation
requires only the sum over $H$, with $R=c'=W=1$.

Set $F=E_G f$ and $V=\one_{\{|F|>N^{d/2-\delta_0}\}}
|F|^{p-2}F$. Extend $V$ by zero in time. For $I=\langle F,V\rangle$ we have
$\|V\|_{p'}=I^{1-1/p}$. As $\phi=1$ on the frequency box after scaling,
Cauchy--Schwarz on the frequency side gives
$$
I^2\le\sum_{n\in\Z^d}|\phi(n/N)|^2
\left|\int V(t,x)e(-n\cdot x-tQ(n))\dd x\dd t\right|^2
=\langle K_N*V,V\rangle .
$$
Outside \eqref{large}, use the kernel supremum and
$\|V\|_1\le N^{-d/2+\delta_0}I$. Combining the two parts,
$$
I^2\lesssim N^{2s(p)} I^{2-2/p}
+N^{2\delta_0-\kappa}I^2.
$$
Take $2\delta_0<\kappa$ and absorb the last term for large $N$.
Bounded $N$ follows by Cauchy--Schwarz.
\end{proof}

\section{The strict range above the signature threshold}\label{removal}
We give the reduction to the decoupling theorem for the
standard signs in some detail because the change of variables
need not preserve the integer lattice. With $r=\pa$, we use
\begin{equation}\label{loss}
\|E_G f\|_{L^r([0,1]\times\T^d)}
\lesssim_\epsilon N^{s(r)+\epsilon}\|f\|_2 .
\end{equation}
Write $G=L^{\mathsf T}JL$ for a diagonal sign matrix $J$
with $L,L^{-1}$ uniformly bounded. Choose a fixed large $C$
and $R=CN$. The points $\xi_n=Ln/R$ lie in
$[-1/4,1/4]^d$ and are separated by $c/R$.
Use variables $y=R L^{-\mathsf T}x$, $s=R^2t$.
The resulting phases are $y\cdot\xi_n+s\,\xi_n^{\mathsf T}J\xi_n$.

Multiply the sum by $\chi((y,s)/R^2)$, where $\chi$ is
Schwartz, has Fourier support in a small fixed ball and
has modulus at least one on a fixed ball containing
$L^{-\mathsf T}[0,1]^d\times[0,1]$ for all allowed $L$. One can take a dilate
of the inverse Fourier transform of a smooth bump of nonzero
integral. This product has Fourier support in the $R^{-2}$
neighborhood of the truncated graph. Apply the $\ell^2$ decoupling theorem for signed paraboloids in \cite{BD}
at $\delta=R^{-2}$ and exponent $r$.
In ambient dimension $n=d+1$ the smaller sign count is $v=d-a$.
The two branches of the decoupling bound meet at
$2(n+1-v)/(n-1-v)=2+4/a=r$. Thus the cost is
$\delta^{-(n-1)/4+(n+1)/(2r)-\epsilon/2}=R^{s(r)+\epsilon}$.

Each decoupling box meets only boundedly many Fourier bumps
by separation. Each bump meets only boundedly many boxes
for the regular cover by tangent boxes. Even if cut by
a boundary, its inverse Fourier transform has $L^r$ norm at
most $C|f(n)|R^{2(d+1)/r}$ by Hausdorff--Young. The square sum
therefore costs $O(R^{2(d+1)/r}\|f\|_2)$.
On the left, integration in $y$ over $L^{-\mathsf T}[0,R^2]^d$
and in $s$ over $[0,R^2]$ sees at least a constant multiple
of $R^d$ spatial periods in the original variables. Here the
ball on which $|\chi|\ge1$ is chosen large enough for this
whole region after division by $R^2$. Indeed the corresponding $x$ region is $[0,R]^d$, so
$$
\int_{L^{-\mathsf T}[0,R^2]^d}\int_0^{R^2}
|E_G f(L^{\mathsf T}y/R,s/R^2)|^r\dd s\dd y
\ge\frac{R^{d+2}\lfloor R\rfloor^d}{|\det L|}
\|E_G f\|_{L^r([0,1]\times\T^d)}^r.
$$
The factor $R^{2(d+1)/r}$ cancels after taking the $r$th root. This proves \eqref{loss}.

Now fix $\pa<p<\infty$ and $\|f\|_2=1$. Use Lemma~\ref{high}
above its threshold. Below it, \eqref{loss} bounds the $p$th
moment by a constant times
$$
N^{(d/2-\delta_0)(p-r)+r s(r)+r\epsilon}
=N^{ps(p)-\delta_0(p-r)+r\epsilon}.
$$
Choose $r\epsilon<\delta_0(p-r)$. This gives \eqref{scaling}
for $p>\pa$, the case $p=\infty$ following directly from
Cauchy--Schwarz. Only finitely many signatures occur, so for fixed $p$ we may take the largest
constant among those satisfying $p>\pa$. This proves Theorem~\ref{main}.

\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}